\documentclass[12pt,letterpaper]{amsart}
\usepackage[left=3cm,right=3cm,top=2cm,bottom=2cm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Ramanujan-type congruences for the Rogers--Ramanujan functions},pdfauthor={Qi-Yang Zheng}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\lcm}{lcm}

\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\ii}{\mathrm i}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\ls}[2]{(\frac{#1}{#2})}
\newcommand{\f}{\mathbf f}
\newcommand{\vc}{\mathbf c}
\newcommand{\calT}{\mathcal T}
\newcommand{\calD}{\mathcal D}
\newcommand{\calV}{\mathcal V}

\newcommand{\GG}{\mathbf G_p}
\newcommand{\Fp}{\mathbf F_{p,a}}
\newcommand{\bmat}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\newcommand{\good}{\mathcal B}
\newcommand{\res}{\varepsilon}
\begin{document}
\title[Congruences for the Rogers--Ramanujan functions]{Ramanujan-type congruences for the Rogers--Ramanujan functions}
\author{Qi-Yang Zheng}
\date{}
\begin{abstract}
Let $g(n)$ and $h(n)$ denote the numbers of partitions of $n$ into
parts congruent to $\pm1$ and $\pm2$ modulo $5$, respectively.
For each $A\ge1$ and $m>1$ we give a bijection between the residues
$B$ for which $g(An+B)\equiv0\pmod m$ for all $n\ge0$ and those for
which $h(An+B)\equiv0\pmod m$ for all $n\ge0$. Such progressions
exist for some $A$ if and only if $(m,15)=1$. We determine the
least $A$ and all corresponding residues for ten moduli. For
$p=7,11,13,17$ and $19$, we also determine the least positive integer
$D$ for which $p\ell^D$ gives congruences modulo $p$ for every
prime $\ell\nmid30p$ whenever $p\mid60B+\res$ and
$v_\ell(60B+\res)=D-1$. Here $\res=-1$ for~$g$ and
$\res=11$ for~$h$.
\end{abstract}
\maketitle
\section{Introduction}

Let $g(n)$ (resp. $h(n)$) denote the number of partitions of $n$
into parts congruent to $\pm1$ (resp. $\pm2$) modulo $5$. We put
$g(0)=h(0)=1$ and $g(n)=h(n)=0$ if $n$ is negative or is not an
integer. For example, $g(6)=3$ and $h(6)=2$, since the partitions
counted by $g(6)$ are
\[
  6,\qquad 4+1+1,\qquad 1+1+1+1+1+1,
\]
and those counted by $h(6)$ are $3+3$ and $2+2+2$.
The Rogers--Ramanujan identities give
\begin{align*}
 G(q)&=\sum_{n\ge0}g(n)q^n
 =\frac{1}{(q;q^5)_\infty(q^4;q^5)_\infty}
 =\sum_{n\ge0}\frac{q^{n^2}}{(q;q)_n},\\
 H(q)&=\sum_{n\ge0}h(n)q^n
 =\frac{1}{(q^2;q^5)_\infty(q^3;q^5)_\infty}
 =\sum_{n\ge0}\frac{q^{n^2+n}}{(q;q)_n},
\end{align*}
where $(a;q)_n=\prod_{0\le j<n}(1-aq^j)$ and
$(a;q)_\infty=\prod_{j\ge0}(1-aq^j)$.

Gordon \cite{Gordon} studied the parity of $g(2n+1)$ and $h(2n)$.
Hirschhorn \cite[Theorem 3]{Hirschhorn} proved that
\begin{align*}
 g(98n+B)&\equiv0\pmod2
   &&(B=23,37,51,65,79,93),\\
 h(98n+B)&\equiv0\pmod2
   &&(B=6,20,34,62,76,90).
\end{align*}
Why do the two congruences have the same common difference and
the same number of residues? Does this hold for other moduli?
For example, we have
\begin{equation}\label{eq:fortynine}
\begin{split}
 g(582169n+2200)&\equiv0\pmod{49},\\
 h(582169n+216)&\equiv0\pmod{49}.
\end{split}
\end{equation}
In each case there are exactly $432$ residues modulo $582169$.

\subsection{Admissible moduli}
For $f=g$ or $h$ and positive integers $A,m$ with $m>1$, let
\[
 \good_f(A,m)=\{0\le B<A:f(An+B)\equiv0\pmod m
                        \text{ for all }n\ge0\}.
\]
We write $\rad(n)=\prod_{p\mid n}p$, where $p$ runs over primes, and $\rad(1)=1$.

\begin{theorem}\label{main}
Let $d$ be an integer such that $(d,60A)=1$ and $d\equiv\pm2\pmod5$.
Then
\[
 B\longmapsto \frac{d^2(60B-1)-11}{60}\pmod A
\]
is a bijection from $\good_g(A,m)$ to $\good_h(A,m)$.
Moreover, there is an $A$ for which these sets are nonempty if and
only if $(m,15)=1$.
\end{theorem}

For example, in \eqref{eq:fortynine} the choice $d=17$ sends $2200$
to $53626$ and $34246$ to $216$. Thus a bijection need not preserve the least residue. Put
\[
 f_{-1}(n)=g(n),\qquad f_{11}(n)=h(n),\qquad
 \beta=60B+\res\quad(\res=-1,11).
\]
Write $r_{-1}=59$ and $r_{11}=11$. We use $59$ in place of $-1$ when $m$ is even.

\begin{theorem}\label{allm}
Suppose that $(m,15)=1$. Write $\rad(m)=sP$, where $P$ is odd
and $s=1$ or $2$. There exists a positive integer $D$ depending only
on $m$ such that for each prime $\ell\nmid30m$, each positive multiple
$N$ of $D$, and each positive integer $c$ satisfying
\[
       P\ell^{N-1}c\equiv r_{\res}\pmod{60s},\qquad \ell\nmid c,
\]
we have
\begin{equation}\label{eq:all}
 f_{\res}\left(sP\ell^N n+
            \frac{P\ell^{N-1}c-\res}{60}\right)\equiv0\pmod m
 \qquad(n\ge0).
\end{equation}
\end{theorem}

Taking $0<c<60s\ell$, we obtain $\ell-1$ different residues for each
function. Varying $N$ for a fixed $\ell$ gives disjoint progressions,
since $v_\ell(60B+\res)=N-1$.

\subsection{The least exponents}
Fix a prime $p\ge7$ and a prime $\ell\nmid30p$.
For example, taking $p=7$ and $\ell=13$, we shall prove that
\begin{equation}\label{eq:seven}
\begin{split}
 g(15379n+1045+1183j)&\equiv0\pmod7\quad(0\le j\le12,\ j\ne8),\\
 h(15379n+335+1183j)&\equiv0\pmod7\quad(0\le j\le12,\ j\ne6).
\end{split}
\end{equation}
Here $15379=7\cdot13^3$. If we require $7\mid\beta$ and
$v_{13}(\beta)=N-1$, then the possible exponents $N$ for the
common difference $7\cdot13^N$ are precisely $3,6,9,\ldots$.
Without these two conditions, every $N\ge3$ is possible.

\begin{theorem}\label{period}
Let $p\ge7$ and $\ell\nmid30p$ be primes. There is a positive
integer $D(p,\ell)$ with the following properties for $N\ge1$.
\begin{enumerate}
\item Suppose that $0\le B<p\ell^N$, $p\mid\beta$ and
$v_\ell(\beta)=N-1$. Then $B\in\good_{f_{\res}}(p\ell^N,p)$
if and only if $D(p,\ell)\mid N$.
\item We have $\good_{f_{\res}}(p\ell^N,p)\ne\varnothing$ if and
only if $N\ge D(p,\ell)$.
\end{enumerate}
The least positive integer $D_p$ for which \eqref{eq:all} holds
with $m=p$ and $N=D_p$ for every prime $\ell\nmid30p$ is given by
\[
\begin{array}{c|rrrrr}
p&7&11&13&17&19\\ \hline
D_p&168&660&1092&2448&1238040
\end{array}
\]
for the five primes indicated.
\end{theorem}

In particular, $D_p$ is the least common multiple of the $D(p,\ell)$.
The least exponent when the conditions on $\beta$ are omitted is
$\max_{\ell}D(p,\ell)$, by part (2).

\subsection{The least common differences}
Let $A_m$ denote the least positive integer $A$ for which
$\good_g(A,m)$ is nonempty. By Theorem~\ref{main}, we may replace
$g$ by $h$ in this definition.

\begin{theorem}\label{minimum}
For the ten moduli in Table~\ref{tab:main}, the values of
$A_m$, $\min\good_g(A_m,m)$ and $\min\good_h(A_m,m)$ are given
in the columns headed $A_m$, $B_g$ and $B_h$, respectively.
The last column gives the cardinality of either set.
\end{theorem}

\begin{table}[ht]
\caption{The least common differences and residues.}\label{tab:main}
\centering\small
\begin{tabular}{r l r r r r}
\toprule
$m$&Factorization of $A_m$&$A_m$& $B_g$& $B_h$ &Number\\
\midrule
2&$2\cdot7^2$&98&23&6&6\\
4&$2\cdot7^4$&4802&303&1126&6\\
7&$7\cdot13^3$&15379&1045&335&12\\
8&$2\cdot73^2$&10658&101&130&72\\
11&$11^2\cdot19^2$&43681&1571&1111&18\\
13&$13\cdot11^2\cdot19^2$&567853&317&1947&180\\
17&$17\cdot11^6$&30116537&775729&2418449&10\\
19&$19\cdot28283^2$&15198633691&62694&385120&28282\\
49&$7^2\cdot109^2$&582169&2200&216&432\\
121&$11^3\cdot173^2$&39835499&203399&65241&172\\
\bottomrule
\end{tabular}
\end{table}

Ono \cite{Ono}, Lovejoy \cite{Lovejoy} and the author
\cite[Sections 3 and 5]{Zheng} used modular forms and Hecke operators
to study congruences for partition functions. In our case a modular
transformation of one of the two functions involves both of them.
We use this fact twice. First, it gives the bijection in
Theorem~\ref{main}. Secondly, it permits us to check the two
congruences simultaneously. For instance, the two values $g(317)$
and $h(1947)$ suffice to prove all the congruences in the row $m=13$
of Table~\ref{tab:main}. The proof that there is no smaller common
difference requires a separate argument.

In Section~\ref{sec:reduction} we reduce a given congruence to a
Hecke congruence. In Sections~\ref{sec:hecke} and \ref{sec:exist}
we construct holomorphic modular forms and prove
Theorems~\ref{main} and \ref{allm}. We consider the parity in
Section~\ref{sec:parity} and give a criterion modulo a prime in
Section~\ref{sec:prime}. Section~\ref{sec:indices} is devoted to
Theorem~\ref{period}. We prove Theorem~\ref{minimum}
in Section~\ref{sec:min} and give further examples in
Section~\ref{sec:examples}.
\section{A reduction of the common difference}\label{sec:reduction}

\subsection{The two Rogers--Ramanujan functions}
Let $q=e^{2\pi\ii z}$, $x=q^{1/60}$ and $\zeta_j=e^{2\pi\ii/j}$.
Put
\[
 \f(z)=\binom{x^{-1}G(q)}{x^{11}H(q)}
       =\sum_{i\in\ZZ}\vc(i)x^i,\qquad
 \vc(i)=\binom{g((i+1)/60)}{h((i-11)/60)}.
\]
For $S=\bmat0{-1}10$ and $T=\bmat1101$, the transformation formulas
in \cite[(2.25) and (5.5)]{HW} give
$\f(\gamma z)=\rho(\gamma)\f(z)$, where
\begin{align*}
 \rho(S)&=\frac2{\sqrt5}
 \begin{pmatrix}\sin(2\pi/5)&\sin(\pi/5)\\
                 \sin(\pi/5)&-\sin(2\pi/5)\end{pmatrix},\\
 \rho(T)&=\diag(\zeta_{60}^{-1},\zeta_{60}^{11}).
\end{align*}

Let $D(z)=\eta(z)^2=x^5\prod_{n\ge1}(1-q^n)^2$, and let $\nu$ be
its character of weight $1$ on $\SL(\ZZ)$. By the eta-quotient
criterion \cite[Theorem 4]{Zheng}, $\eta(12z)^2$ has character
$\ls{-4}{\cdot}$ on $\Gamma_0(144)$. Since
$\diag(12,1)^{-1}\Gamma(12)\diag(12,1)\subseteq\Gamma_0(144)$,
$\nu$ is trivial on $\Gamma(12)$.
Now $(\nu^5\rho)(T)^5=I$. The quotient of $\SL(\ZZ)$ by the normal
closure of $T^5$, modulo the image of $\{\pm I\}$, is a quotient
of the $(2,3,5)$ triangle group of order $60$. Before dividing out
the center, the quotient maps onto $\SL(\FF_5)$ of order $120$.
Thus $\nu^5\rho$ factors through $\SL(\FF_5)$, and $\rho$ factors
through $\SL(\ZZ/60\ZZ)$.

For $(d,60)=1$ take $\sigma_d\in\SL(\ZZ)$ congruent to
$\diag(d^{-1},d)$ modulo $60$. Write $R_d=\rho(\sigma_d)$ and
$J=\bmat0{-1}10$. Taking $u$ with $ud\equiv1\pmod{60}$ and using
$T^uST^dST^uS^{-1}$, we obtain
\[
\begin{array}{c|cccc}
 d\bmod60&1,19,41,59&11,29,31,49&7,13,47,53&17,23,37,43\\ \hline
 R_d&I&-I&J&-J .
\end{array}
\]
Define $\chi$ by $(1,\ii)R_d=\chi(d)(1,\ii)$. If
$\gamma=\bmat abcd\in\Gamma_0(3600)$, then
$\bmat a{60b}{c/60}d\equiv\sigma_d\pmod{60}$. It follows that
\begin{equation}\label{eq:Y}
 Y(z)=(1,\ii)\f(60z)=\sum_{i\in\ZZ}a(i)q^i
\end{equation}
is a weakly holomorphic modular form of weight zero and character
$\chi$ on $\Gamma_0(3600)$. Its only negative term at infinity is
$q^{-1}$. The two components have disjoint supports, both contained
in $i\equiv3\pmod4$.

\subsection{Squares of units}
For $F(z)=\sum_i a_F(i)q^i$, write
\[
 P_{\alpha,M}F=\frac1M\sum_{j\bmod M}\zeta_M^{-\alpha j}F(z+j/M)
              =\sum_{i\equiv\alpha\pmod M}a_F(i)q^i.
\]
If $\Omega$ is a set of residues modulo $M$, we write $\Pi_\Omega$
for the sum of the corresponding projections.

\begin{lemma}\label{square}
Let $F$ be a weakly holomorphic modular form of integral weight $k$ on
$\Gamma_0(K)$ with Dirichlet character $\psi$ and integral
coefficients in a cyclotomic field. If $P_{\alpha,M}F\equiv0\pmod m$,
then $P_{u^2\alpha,M}F\equiv0\pmod m$ for every $(u,M)=1$.
The projection onto a union of orbits under multiplication by unit
squares has character $\psi$ on $\Gamma_0(KM^2)$.
\end{lemma}

\begin{proof}
We use the $q$-expansion principle of Deligne and Rapoport in the
form given by Radu \cite[Theorem 4.7]{Radu} and Raum
\cite[Theorem 2.2]{Raum}. At level $\Gamma(L)$ a congruence to zero
modulo a power of a prime ideal above $p$ is preserved by slashing
with a matrix whose lower left entry is divisible by the $p$-part
of $L$. For weakly holomorphic forms we first multiply by a
sufficiently large power of $\Delta$ and then divide it out. We
may enlarge the cyclotomic field and use the corresponding
ramification indices.

Put $u_v=\bmat1v01$. Take $\gamma=\bmat abcd\in\Gamma_0(KM^2)$
and $j'\equiv d^2j\pmod M$. Then
\[
 u_{j/M}\gamma u_{-j'/M}
 =\begin{pmatrix}
 a+cj/M & b+(dj-aj')/M-cjj'/M^2\\
 c &d-cj'/M
 \end{pmatrix}\in\Gamma_0(K).
\]
The character of this matrix is $\psi(d)$. Hence
\[
 (P_{\alpha,M}F)|_k\gamma=\psi(d)P_{d^{-2}\alpha,M}F .
\]
This gives the assertion concerning the character. Any unit modulo
$M$ lifts to a unit modulo $KM^2$. Applying the expansion principle
to the projected series proves the first assertion. The coefficients
of this series are integral even when $p\mid M$.
\end{proof}

\begin{proof}[Proof of the bijection in Theorem~\ref{main}]
We have $B\in\good_{f_{\res}}(A,m)$ if and only if
$P_{\beta,60A}Y\equiv0\pmod m$. The convention $0\le B<A$ takes
care of the negative indices. The unit squares modulo $60$ are $1$
and $49$. For the specified $d$, we have $-d^2\equiv11\pmod{60}$.
Apply Lemma~\ref{square} first with $d$ and then with its inverse
modulo $60A$. The map on the residues is affine with leading
coefficient $d^2$ prime to $A$.
\end{proof}

Let $L$ denote the largest divisor of $A$ prime to $30$. Let $Z$ be
the projection of $Y$ onto the orbit of $\beta$ modulo $L$ under
multiplication by unit squares. For an odd prime a unit is a square
modulo any power of the prime if and only if it is a square modulo
the prime. For $2^e$ with $e\ge3$ the unit squares are precisely
the residues congruent to $1$ modulo $8$. Since the two supports
of $Y$ are $-1$ and $11$ modulo $60$, Lemma~\ref{square} and the
Chinese remainder theorem give
\begin{equation}\label{eq:L}
 B\in\good_{f_{\res}}(A,m)\quad\Longleftrightarrow\quad
 \begin{cases}
 Z\equiv0\pmod m,&2\nmid A,\\
 P_{\beta,8}Z\equiv0\pmod m,&2\mid A .
 \end{cases}
\end{equation}

\begin{lemma}\label{remove2}
For $m$ odd the second condition in \eqref{eq:L} is equivalent
to the first one.
\end{lemma}

\begin{proof}
Let $C=225L^2$ and $V(z)=Z(z/4)$. We first show that
$V(\gamma z)$ is a root of unity times $V(z)$ for
$\gamma=\bmat abcd\in\Gamma_0(C)$. For $Y(z/4)=(1,\ii)\f(15z)$
we use the matrix $\bmat a{15b}{c/15}d$, which is diagonal modulo
$5$. Take $d_0\equiv d\pmod5$ prime to $60$. Since $\nu^5\rho$
factors modulo $5$, this matrix acts by a scalar times $R_{d_0}$.
For the projection we use the translates by $4j/L$. Taking
$j'\equiv d^2j\pmod L$ as in Lemma~\ref{square}, we see that the
diagonal entries change by multiples of $60$, the upper right entry
by a multiple of $4$, and the lower left entry is unchanged.
After conjugation by $\diag(15,1)$ the matrix is unchanged modulo
$60$. This proves the assertion about $V$.

Since the support of $Z$ modulo $8$ is contained in $\{3,7\}$, the
hypothesis implies
\[
 Z(z)+\zeta_8^{-\beta}Z(z+1/8)\equiv0\pmod m .
\]
Apply the expansion principle at level $3600L^2\cdot64$ with
$\gamma=\bmat10C1$. This is permissible since $m$ is odd.
The two functions $Z(\gamma z)$ and $Z(\gamma z+1/8)$ are,
up to roots of unity,
\[
               Z((z+b)/16),\qquad Z((z+b')/64),
\]
where $Cb\equiv1\pmod4$ and $(8+C)b'\equiv1\pmod{16}$.
Indeed, the matrices for $4\gamma z$ and $4\gamma z+1/2$ are
$\bmat40C1$ and $\bmat{8+C}1{2C}2$. On removing the right factors
$\bmat1b04$ and $\bmat1{b'}0{16}$, respectively, the left factors
belong to $\Gamma_0(C)$. If $Z$ is nonzero modulo a prime ideal
power in $m$, its first nonzero exponent $n$ is different from zero.
The terms of orders $n/16$ and $n/64$ cannot cancel.
\end{proof}

\subsection{The reduction for an odd prime power}
Let $p$ be an odd prime and $a\ge1$. Put
\begin{equation}\label{eq:bt}
 \begin{split}
 b&=\begin{cases}
  \min\{v_p(A),v_p(\beta)+1\},&p\ge7,\\
  0,&p=3,5,
 \end{cases}\\
 t&=\prod_{\substack{\ell\mid A,\ \ell\nmid30p\\
            0<v_\ell(\beta)<v_\ell(A)}}\ell^{v_\ell(\beta)},\qquad
 R=\rad(t).
 \end{split}
\end{equation}
Let $\Omega$ denote the orbit of $\beta$ under multiplication by
unit squares modulo $p^b$. For $b=0$ take $\Pi_\Omega$ to be the
identity. Write $T_j$ for the usual Hecke operator on scalar forms.
For weight zero and $(j,K)=1$ it is given by
\[
 [q^i]T_j F=\sum_{d\mid(i,j)}\psi(d)d^{-1} a_F(ij/d^2).
\]

\begin{proposition}\label{red}
With the above notation we have
\begin{equation}\label{eq:red}
 B\in\good_{f_{\res}}(A,p^a)
 \quad\Longleftrightarrow\quad T_t\Pi_\Omega Y\equiv0\pmod{p^a}.
\end{equation}
If the congruence holds, then it also holds with $A$ replaced by
$p^btR$ and $B$ reduced modulo $p^btR$. Moreover,
\begin{equation}\label{eq:obstruction}
 p\ge7,\qquad p\mid A,\qquad \leg{-\beta}{p}\ne1.
\end{equation}
\end{proposition}

\begin{proof}
We recall two consequences of Raum \cite[Theorem 3.1(3),
(3.4) and (3.5)]{Raum}. Let $F$ have integral weight, level $K$,
Dirichlet character, $p$-integral coefficients and zero constant
term. Let $\ell\nmid Kp$ be a prime. If the coefficients on
$i\equiv0\pmod{\ell^e}$ vanish modulo a prime ideal above $p$,
then all the coefficients vanish. The same holds for one residue
class modulo $\ell$, since $p$ is odd. In the second assertion the
possible exception $i=0$ has already been excluded.

For the forms used here the coefficients are in $\ZZ_{(p)}[\ii]$.
Apply these assertions at all primes over $p$. Since $p$ is unramified
in $\ZZ[\ii]$, we can divide the resulting form by $p$ and repeat.
This proves both assertions modulo $p^a$. To remove a condition
at one prime in the presence of other conditions, we first project
onto the square orbits at the other primes. By Lemma~\ref{square}
this preserves a Dirichlet character and does not introduce $\ell$
into the level.

By \eqref{eq:L} and Lemma~\ref{remove2}, we may work with $L$ alone.
Replacing $L$ by $L_0=(L,\beta\rad(L))$ does not change the orbit
condition, by lifting square roots at odd primes. We have $p^b\parallel
L_0$ when $b>0$. Put $F=\Pi_\Omega Y$. Its level divides
$3600p^{2b}$. Remove each $\ell^e\parallel L_0/p^b$ for which
$\ell^e\mid\beta$ by the first assertion. The remaining product is
$tR'$, where $R'$ is square-free, $R\mid R'$ and
$(\beta/t,R')=1$. We are left with
\[
              a_F(ti)\equiv0\pmod{p^a}
              \quad(i\equiv\beta/t\pmod{R'}).
\]
Here $(i,t)=1$. Thus $a_F(ti)=[q^i]T_tF$ on this progression.
The form $T_tF$ has zero constant term. The second assertion removes
all the prime factors of $R'$. Conversely, if $T_tF$ vanishes, the
same coefficient identity proves the original congruence. This
proves \eqref{eq:red}. Deleting the primes of $R'/R$ leaves
\eqref{eq:red} unchanged, giving the assertion about $p^btR$.

Finally, if $-1\in\Omega$, then $[q^{-t}]T_tF=\chi(t)/t$ is a
$p$-adic unit. Hence $b\ne0$. If $\ls{-\beta}{p}=1$, then $b=1$
and $-1\in\Omega$, again a contradiction.
\end{proof}

\begin{remark}
There is a short proof for $p=5$. Put $E_j=(q^j;q^j)_\infty$ and
write $E_1^{-2}=\sum_{n\ge0}p_2(n)q^n$. By Jacobi's identity,
\[
 \frac{1}{E_1^2}\equiv
 \frac{1}{2E_5}\sum_{j\in\ZZ}(-1)^j(2j+1)q^{j(j+1)/2}
 \equiv G(q^5)+2qH(q^5)\pmod5 .
\]
For the second congruence, pair $j$ with $-j-1$. The terms with
$j\equiv2\pmod5$ vanish. Taking $j=5k,5k+1$ and applying Jacobi's
triple product gives the result. A congruence for $g$ or $h$ would
therefore give one for $p_2(5An+5B+u)$ with $u=0$ or $1$,
respectively. Both $24(5B+u)-2$ and $-2$ are quadratic nonresidues
modulo $5$. This contradicts Andersen \cite[Theorem 1.4]{Andersen}
applied to $\eta^{-2}$.
\end{remark}
\section{Holomorphic modular forms and Hecke operators}\label{sec:hecke}

\subsection{A Hecke operator on the two functions}
Let $\lambda$ be a representation of $\SL(\ZZ)$ which factors
modulo $60$. Suppose that $\mathbf V=\sum_i V(i)x^i$ satisfies
$\mathbf V|_k\gamma=\lambda(\gamma)\mathbf V$. We normalize the
slash operator by
\[
 (F|_k\gamma)(z)=(\det\gamma)^{k/2}(cz+d)^{-k}F(\gamma z)
       \qquad\left(\gamma=\bmat abcd\right).
\]
For $(j,60)=1$, put
\[
 \calT_j^{(k)}\mathbf V
 =j^{k/2-1}\sum_{ad=j}\sum_{0\le v<d}
 \mathbf V\big|_k\sigma_a\bmat a{60v}0d.
\]
We omit the superscript when the weight is clear. This is the
normalization in which the coefficient of $V(ij)$ is $1$.
For the Hecke action on the Rogers--Ramanujan functions, see
also Harvey and Wu \cite[Sections 4 and 5]{HW}.

\begin{lemma}\label{hecke}
Put $D_j=\diag(1,j)$ modulo $60$. Then $\calT_j\mathbf V$ has
representation $\lambda\circ\operatorname{Ad}(D_j)$, where
$\operatorname{Ad}(D_j)\gamma=D_j\gamma D_j^{-1}$. Moreover,
\begin{equation}\label{eq:hecke}
 [x^i]\calT_j\mathbf V
   =\sum_{d\mid(i,j)}d^{k-1}\lambda(\sigma_d)V(ij/d^2).
\end{equation}
\end{lemma}
\begin{proof}
Since $(d,60)=1$, the matrices in the sum form a complete set of
representatives for the left action of $\SL(\ZZ)$ on the integral
matrices of determinant $j$. Each representative is congruent to
$D_j$ modulo $60$. Right multiplication by $\gamma$ permutes the
representatives up to left factors, all congruent to
$D_j\gamma D_j^{-1}$. This gives the transformation law.
The sum over $v$ is zero unless the input index is divisible by $d$.
Writing this index as $dn$, the surviving term is
$a^{k-1}\lambda(\sigma_a)V(dn)x^{an}$. Comparing coefficients
gives \eqref{eq:hecke}.
\end{proof}

In particular the action on diagonal matrices does not change.
When it is given by $R_d$, multiplication by $(1,\ii)$ and replacing
$z$ by $60z$ give the scalar Hecke formula with character $\chi$.
For a prime $\ell\nmid60$ we have
\begin{equation}\label{eq:rec}
 \calT_{\ell^{j+1}}=\calT_\ell\calT_{\ell^j}
       -\ell^{k-1}R_\ell\calT_{\ell^{j-1}}\qquad(j\ge1).
\end{equation}
The operators of relatively prime indices multiply, and the
$R_d$ commute with these operators. These assertions follow
directly from \eqref{eq:hecke}.

\subsection{A lift modulo a prime power}
For a series in $x$ we write $U_p\sum_i V(i)x^i=\sum_i V(pi)x^i$.
The following construction allows us to keep the level fixed
when the power of $p$ increases.

\begin{proposition}\label{lift}
Let $p\ge7$ be a prime, $a\ge1$ and $k=p^{a-1}(p-1)$. Then
\[
 \Fp=\frac{\calT_p^{(p^a)}(D^{p^a}\f)}{D^{p^{a-1}}}
\]
is a holomorphic vector-valued modular form of weight $k$, with
integral coefficients. We have
\begin{equation}\label{eq:lift}
                  \Fp\equiv U_p\f=:\GG\pmod{p^a}.
\end{equation}
The diagonal action of $\Fp$ is $R_d$. The two components of
$\calT_j\Fp$ are supported on
$i\equiv-1/(pj),11/(pj)\pmod{60}$, respectively.
\end{proposition}

\begin{proof}
The first $x$-exponent of $D^{p^a}\f$ is $5p^a-1$. Thus the
numerator starts at an exponent at least
$\lceil(5p^a-1)/p\rceil=5p^{a-1}$. Since $D$ has no zero in
the upper half plane, the quotient is holomorphic there and at
infinity. The transformation law in Lemma~\ref{hecke} gives
holomorphy at all the cusps. We have $\nu(\sigma_d)^2=1$
since every unit modulo $12$ has square $1$. Thus the coefficients
are integral and $\nu(\sigma_d)^k R_d=R_d$.
The two eigenvalues at $T$ are obtained by subtracting
$5p^{a-1}$ from the exponents $(5p^a+\res)p^{-1}$ modulo $60$.
Applying Lemma~\ref{hecke} once more gives the asserted supports.

Raising $D(z)^p\equiv D(pz)\pmod p$ successively to the $p$-th
power, we obtain
\[
 D(z)^{p^a}\equiv D(pz)^{p^{a-1}}\pmod{p^a}.
\]
In \eqref{eq:hecke} the term with $d=p$ is divisible by $p^a$.
Taking $U_p$ of the product and dividing by $D^{p^{a-1}}$ proves
\eqref{eq:lift}.
\end{proof}

\subsection{A simultaneous Sturm bound}
\begin{lemma}\label{sturm}
Let $\mathbf V$ be holomorphic of integral weight $k\ge1$ with
$p$-integral coefficients. Suppose that its representation
$\lambda$ factors modulo $60$ and all the matrices of $\lambda$
and their inverses are integral at the primes over $p$.
If both components vanish modulo $p^a$ through $x^{5k}$, including
the constant terms, then $\mathbf V\equiv0\pmod{p^a}$.
\end{lemma}
\begin{proof}
Work first modulo one prime ideal. Let $u,v$ be indeterminates and
put $G_0=\SL(\ZZ/60\ZZ)$. The coefficients in $u,v$ of
\[
             \prod_{\gamma\in G_0}(u,v)\lambda(\gamma)\mathbf V
\]
are modular forms of level one and weight $k|G_0|$. If the first
nonzero vector coefficient has index $i$, each factor has a
nonzero linear form as its coefficient at $x^i$. Their product
is nonzero over the residue field. Hence one of the level one
forms has $q$-order $i|G_0|/60$ modulo the ideal. By Sturm's
theorem \cite{Sturm},
\[
                 i|G_0|/60\le k|G_0|/12.
\]
This gives $i\le5k$. Division by a uniformizer and induction give
the result at each prime ideal power.
\end{proof}

The representations occurring here satisfy the integrality
hypothesis for $p\ge7$, as is seen from $\rho(S)$ and $\rho(T)$.
In particular, for $\calT_j\Fp$ we need only compute
\begin{equation}\label{eq:K}
 K_{p,a}(i,j)=
 \sum_{\substack{d\mid(i,j)\\p\nmid d}}d^{-1}R_d\vc(pij/d^2)
       \pmod{p^a},\qquad 1\le i\le5p^{a-1}(p-1).
\end{equation}
Indeed $k-1\ge a$ and $d^{k-1}\equiv d^{-1}\pmod{p^a}$ when
$p\nmid d$. We have no constant term by Proposition~\ref{lift}.
We write $K_p$ for $K_{p,1}$.
\section{Proofs of Theorems \ref{main} and \ref{allm}}\label{sec:exist}

\subsection{The prime 2}
We need a cusp form which retains the odd arguments of $g$ and
the even arguments of $h$. Put $K=28800$ and
\[
 X=P_{3,8}Y=\frac{Y(z)+\zeta_8^{-3}Y(z+1/8)}2,\qquad
 W=\left(\frac{\eta(480z)^2}{\eta(960z)}\right)^4 .
\]
The support of $X$ is contained in $59,11\pmod{120}$. The
calculation in Lemma~\ref{square} applies at level $K$, since
$64\mid K$, $3600\mid K/8$, and $d^2\equiv1\pmod8$ for odd $d$.
Thus $X$ has character $\chi$ on $\Gamma_0(K)$. The same holds
for $P_{7,8}Y$.

\begin{lemma}\label{dyadic}
For $a\ge1$ let $e=2^{\max(0,a-3)}$. Then
\[
        XW^e\in S_{2e}(\Gamma_0(K),\chi),\qquad
        XW^e\equiv X\pmod{2^a}.
\]
\end{lemma}

\begin{proof}
For the eta-quotient $W$ the two sums in the transformation
criterion are $0$ and $360$, and the product is $240^4$.
By \cite[Theorems 4 and 5]{Zheng}, $W$ has weight $2$ and trivial
character. By Jacobi's triple product,
\[
 W=\left(\sum_{n\in\ZZ}(-1)^n q^{480n^2}\right)^4
 \equiv1\pmod8.
\]
It remains to consider the orders at the cusps.

Let $\gamma\in\SL(\ZZ)$ have first column $(a_0,c)^{\rm t}$. Put
$s=v_2(c)$ and $d=(c,15)$, taking $s=\infty$ if $c=0$.
We use orders in the ordinary variable $q$. The order of $W|_2\gamma$
is
\[
 \frac{8(c,480)^2}{24\cdot480}-
 \frac{4(c,960)^2}{24\cdot960}
 =\begin{cases}
 4^sd^2/1920,&s\le5,\\
 0,&s\ge6.
 \end{cases}
\]
For a matrix of determinant $M>0$ whose first column has greatest
common divisor $r$, remove a left factor in $\SL(\ZZ)$ to obtain
an upper triangular matrix with diagonal entries $r,M/r$. Thus
the pole of $\f$ contributes order at worst $-r^2/(60M)$.
For $Y$ use $\diag(60,1)\gamma$, with $r=(60,c)$.
For $Y(z+1/8)$ the matrix is $\bmat{120}{15}02\gamma$,
with $M=240$ and $r\mid 2^{s+1}d$ if $s\le5$.
Each pole then has order at most $4^sd^2/3600$, which is less
than the order of $W$.

Suppose that $s\ge6$. Write
$\diag(60,1)\gamma=\gamma' U$, where $U$ is upper triangular
and $\gamma'=\bmat{a'}{b'}{c'}{d'}\in\SL(\ZZ)$, with
$c'=c/(60,c)$. Since $16\mid c'$, we have $8\mid d'-a'$.
It follows that $u_{15/2}\gamma'u_{-15/2}$ is integral and
congruent to $\gamma'$ modulo $60$. Hence the two summands in
$2X|_0\gamma$ involve the same matrix $\rho(\gamma')$ acting on
$\f(Uz)$ and $\zeta_8^{-3}\f(Uz+15/2)$, respectively.
Translation by $15/2$ multiplies the term $x^{-1}$ by
$\zeta_8^{-1}$. Since $\zeta_8^{-3}\zeta_8^{-1}=-1$, the poles
cancel. Neither summand has a constant term. This proves the lemma.
\end{proof}

\subsection{A common exponent}
\begin{proof}[Proof of Theorem~\ref{allm}]
For each $p^a\parallel m$ with $p\ge7$ take $V=\Fp$. For $p=2$
take $V=XW^e$ as in Lemma~\ref{dyadic}. Denote the weight by $k$.
For the vector case let $\mathcal H=\calT_\ell$ and
$L_\ell=\ell^{k-1}R_\ell$. For the scalar case take
$\mathcal H=T_\ell$ and $L_\ell=\ell^{k-1}\chi(\ell)$.
Write $V_j$ for the image of $V$ under the operator of index
$\ell^j$ and put $V_{-1}=0$. By \eqref{eq:rec} and its scalar
analogue,
\[
 V_0=V,\qquad V_{j+1}=\mathcal H V_j-L_\ell V_{j-1}\qquad(j\ge0).
\]
As a map on pairs of series modulo $p^a$, this recurrence is
invertible since $L_\ell$ is invertible.

There are only finitely many possible pairs $(V_j,V_{j-1})$
modulo $p^a$, with a bound independent of $\ell$. Indeed, in the
vector case there are at most $16$ representations, determined by
$\ell^j\bmod60$. For each one, Lemma~\ref{sturm} applies to the
difference of two forms with that representation. The coefficients
are rational integers. In the scalar case use the usual Sturm
bound at level $28800$ and coefficients in $\ZZ[\ii]/(2^a)$.
It follows that the initial pair recurs, with period bounded in
terms of $p^a$ only. Taking the least common multiple of all
integers up to these bounds gives a $D$ which works simultaneously
for all the prime powers in $m$ and all the allowed $\ell$.

For $D\mid N$ we have $V_{N-1}\equiv0\pmod{p^a}$. Put
$i=60s\ell n+c$. In the vector case take the coefficient of
$x^{(P/p)i}$, and in the scalar case that of $q^{Pi}$.
These exponents are prime to $\ell$. By \eqref{eq:hecke} only
the divisor $1$ contributes. Using \eqref{eq:lift} or
Lemma~\ref{dyadic}, we obtain \eqref{eq:all} modulo $p^a$.
The choice $r_{-1}=59$ ensures that the argument of $g$ is odd
when $s=2$. Combining the congruences proves the theorem.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Theorem~\ref{allm} proves the sufficiency. If $3$ or $5$ divides
$m$, reduction modulo that prime contradicts \eqref{eq:obstruction}.
\end{proof}

\begin{remark}
For a fixed prime power we can also fix $N=2$ and vary $\ell$.
For $p\ge7$ the width of $a_0/c$ on $\Gamma_0(3600)$ is
$w=3600/(c,60)^2$. The above triangular decomposition shows
that the only possible negative exponent of $Y$ at this cusp is
$-1/w$. The character is trivial on the stabilizer since $60\mid cw$.
Thus $Y$ satisfies Condition C of Treneer with sign $\ls{-1}{p}$,
as $w$ is a square. By \cite[Definition 2.1 and Theorem 1.3]{RSST},
a positive proportion of primes $Q\equiv-1\pmod{3600p^a}$ satisfy
\[
   a(Qv)\equiv0\pmod{p^a}
   \quad(v>0,\ (v,pQ)=1,\ \ls{v}{p}=-1).
\]
Take $v=60pQn+c$ with $c\equiv-\res\pmod{60}$, $Q\nmid c$
and $\ls{c}{p}=-1$ to obtain a progression of difference $pQ^2$.
For $2^a$ apply Serre's theorem as quoted in
\cite[proof of Lemma 3.1]{AO} to $XW^e$ over $\ZZ[\ii]$.
For a positive proportion of primes $Q\equiv-1\pmod{28800\cdot2^a}$
the operator $T_Q$ annihilates $XW^e$ modulo $2^a$. Taking
$v=120Qn+61$ for $g$ and $120Qn+109$ for $h$, with $Q>109$,
gives the two progressions of difference $2Q^2$.
\end{remark}
\section{The parity of the two functions}\label{sec:parity}

For example, there are six congruences of common difference $98$
for each function, whereas there are only five of common difference
$242$. We determine this number for every $A$.

\begin{theorem}\label{parity}
Let $N_2(A)=|\good_g(A,2)|=|\good_h(A,2)|$. If $A$ is odd, then
$N_2(A)=0$. If $A$ is even, put $L=\prod_{\ell\mid A,\ \ell\ge7}
\ell^{a_\ell}$, where $a_\ell=v_\ell(A)$ and $\ell$ runs over primes.
Let
\[
 \begin{split}
 E_\ell&=1+(\ell-1)\sum_{\substack{0\le e<a_\ell\\2\mid e}}
                \ell^{a_\ell-e-1},\qquad R_\ell^*=(E_\ell+1)/2,\\
 S_\ell&=\frac{\ell-1}{2}
       \sum_{\substack{0\le e<a_\ell\\ e\equiv1\pmod4}}\ell^{a_\ell-e-1}.
 \end{split}
\]
Then
\[
 N_2(A)=\frac A{2L}\left(L-\prod_{\ell\mid L} E_\ell
   -\sum_{\substack{P\mid L\\P\equiv11,59\pmod{120}}} S_P
        \prod_{\substack{\ell\mid L\\\ell\ne P}} R_\ell^*\right),
\]
where $P$ runs over primes.
\end{theorem}

\begin{proof}
We first show that $2\mid A$ and $\beta\equiv3\pmod8$ are necessary.
Otherwise take $U=Y$ if $A$ is odd and $U=P_{7,8}Y$ if $A$ is even.
In both cases $U$ has leading term $q^{-1}$ and character $\chi$
on $\Gamma_0(K)$, where $K=28800$. By \eqref{eq:L},
$P_{\beta,L}U\equiv0\pmod2$. Apply the expansion principle at
level $KL^2$ with $\gamma=\bmat10K1$. The term $j=0$ in the
translation sum contributes $q^{-1}/L$. For $0<j<L$ the entries
in the first column of
\[
                    \begin{pmatrix} L+jK&j\\ LK&L\end{pmatrix}
\]
have greatest common divisor $r=(j,L)<L$. After division by $r$
the lower entry is still divisible by $K$. Removing a left factor
in $\Gamma_0(K)$ leaves an upper triangular matrix with diagonal
entries $r,L^2/r$. The first exponent is $-r^2/L^2>-1$.
Since $L$ is odd, we have a contradiction.

Thus $B$ is odd for $g$ and even for $h$. In these two cases
Gordon's parity criterion \cite{Gordon} (see also \cite[p.~1082]{Chen})
says that $f_{\res}(n)$, with $n\equiv B\pmod2$, is odd if and
only if
\begin{equation}\label{eq:gordon}
                 60n+\res=P^{4j+1}u^2,\quad P\nmid u,
\end{equation}
where $P$ is prime, $j\ge0$ and $u$ is a positive integer.
We count the residue classes containing at least one such $n$.
Call $e_\ell=v_\ell(\beta)$ fixed if $e_\ell<a_\ell$ and let
$\mathcal S$ be the set of primes with fixed odd valuations.

Suppose first that $\mathcal S$ is empty. Take $u$ to have
valuation $e_\ell/2$ at each fixed prime and $\lceil a_\ell/2\rceil$
at each remaining prime of $L$, with no other factors. After
cancelling $\ell^{e_\ell}$ at each fixed prime, the congruence
$Pu^2\equiv\beta\pmod{60A}$ prescribes a unit class for $P$ at
that prime. It also prescribes unit classes at $2,3$ and $5$.
The Chinese remainder theorem and Dirichlet's theorem give
arbitrarily large such $P$ with $P\nmid u$. This accounts for
$\prod_{\ell\mid L}E_\ell$ classes modulo $L$.

If $|\mathcal S|\ge2$, \eqref{eq:gordon} is impossible. If
$\mathcal S=\{P\}$, then $e_P\equiv1\pmod4$ is necessary. At
$2,3$ and $5$ solubility is equivalent to $P\equiv11,59\pmod{120}$,
since the unit squares modulo $120$ are $1,49$ and
$\beta\equiv r_{\res}\pmod{120}$. At $P$ the unit $\beta/P^{e_P}$
must be a square. At any other fixed prime $\ell$ the unit
$\beta/(\ell^{e_\ell}P^{e_P})$ must be a square. Each requirement
allows half the units. A zero residue modulo $\ell^{a_\ell}$
imposes no further restriction. The local roots lift to the required
prime powers and can be combined to give arbitrarily large $u$.
This proves the summation term. Each residue modulo $L$ occurs
$A/(2L)$ times as $B$ runs over the permitted parity, which proves
the formula.
\end{proof}

\begin{corollary}\label{parityexists}
We have $N_2(A)>0$ if and only if $2P^2\mid A$ for some prime
$P\ge7$. Moreover,
\[
 N_2(2P^2)=
 \begin{cases}
 (P-1)/2,&P\equiv11,59\pmod{120},\\
 P-1,&\text{otherwise}.
 \end{cases}
\]
The natural density of the common differences admitting such a
congruence is $\frac12(1-75/(8\pi^2))$.
\end{corollary}
\begin{proof}
If $L$ is squarefree, then $\prod E_\ell=L$. Substitution of
$A=2P^2$ gives the two values, and a congruence persists on
passing to any multiple of its common difference. The density
follows from $\prod_{P\ge7}(1-P^{-2})=75/(8\pi^2)$, where
the product is over primes.
\end{proof}
\section{A criterion modulo a prime}\label{sec:prime}

Throughout this section $p\ge7$ is prime. Let $b,t,R$ be as in
\eqref{eq:bt}. We assume \eqref{eq:obstruction}. For $\sigma=\pm1$
write $\Pi_\sigma$ for the projection onto those $x^i$ for which
$\ls{i}{p}=\sigma$.

\begin{proposition}\label{tests}
A residue $B$ belongs to $\good_{f_{\res}}(A,p^a)$ if and only if
the vector in the corresponding row below vanishes modulo $p^a$.
\[
\begin{array}{lll}
\text{Condition}&\text{Vector}&\text{Sign}\\ \hline
p^b\mid\beta & U_p^b\calT_t\f &\\
p\nmid\beta & \Pi_\sigma\calT_t\f &\sigma=-\ls{-t}{p}\\
b\ge2,\ v_p(\beta)=b-1 & \Pi_\sigma U_p^{b-1}\calT_t\f
 &\sigma=\ls{t\beta/p^{b-1}}{p}
\end{array}
\]
The first row is equivalent to
\begin{equation}\label{eq:test}
 K_{p,a}(i,p^{b-1}t)=0\qquad(1\le i\le5p^{a-1}(p-1)).
\end{equation}
\end{proposition}
\begin{proof}
In \eqref{eq:red} the coefficient of index $j$ involves the
indices $jt/d^2$, with $d\mid(j,t)$. Since $p\nmid t$, all these
indices have the same $p$-adic valuation and their unit parts have
the same quadratic character. In the first row put $j=p^bi$.
In the last row put $j=p^{b-1}i$ and compare unit parts with
$\beta/p^{b-1}$. The middle row follows in the same way from
$\ls{-\beta}{p}=-1$. The two components have disjoint supports,
so that the scalar and vector tests agree. Finally, the terms with
$p\mid d$ in \eqref{eq:hecke} vanish modulo $p^a$ at weight
$p^{a-1}(p-1)$. Thus
\[
 U_p^b\calT_t^{(0)}\f\equiv\calT_{p^{b-1}t}\Fp\pmod{p^a}
\]
by Proposition~\ref{lift}. Lemma~\ref{sturm} proves \eqref{eq:test}.
\end{proof}

\subsection{Removal of the projection}
\begin{theorem}\label{sign}
Suppose that $B\in\good_{f_{\res}}(A,p)$.
\begin{enumerate}
\item If $p\nmid\beta$, then $U_p\calT_t\f\equiv0\pmod p$ and
\[
                        t>5(p-3)(p+1)/2 .
\]
\item If $b\ge2$ and $v_p(\beta)=b-1$, then
$U_p^{b-1}\calT_t\f\equiv0\pmod p$. In particular the congruence
holds with common difference $p^{b-1}tR$ and the residue reduced
accordingly.
\end{enumerate}
\end{theorem}

\begin{proof}
Work modulo $p$. In the last two rows of Proposition~\ref{tests}
write $\Phi$ for a component before applying $\Pi_\sigma$ and put
$\Psi=U_p\Phi$, $r=(p-1)/2$ and $\Theta=x\,d/dx$. Since
$\Pi_\sigma\Phi=0$ and the coefficients belong to $\FF_p$, we have
\begin{equation}\label{eq:frob}
                     \Psi^p=\Phi+\sigma\Theta^r\Phi.
\end{equation}
Indeed, the right hand side retains just the terms of $\Phi$
whose indices are divisible by $p$. The series $\Psi$ is the
reduction of a holomorphic form of weight $p-1$ with zero constant
term, by the proof of Proposition~\ref{tests}. The weight $k$ of
a lift of $\Phi$ is $0$ in part (1) and $p-1$ in part (2).

We use the filtration of Katz \cite[pp.~53--55, 60]{Katz} on
a fixed component of the full level $60$ curve over
$\overline{\FF}_p$. The Hasse invariant $\mathcal A$ has weight
$p-1$, expansion $1$ and simple zeros at the supersingular points.
For weakly holomorphic forms we allow poles at the cusps in
computing the least weight. The same filtration rule applies,
since multiplication by a power of $\Delta^p$ clears these poles,
does not change divisibility by $\mathcal A$ and commutes with
$\Theta$ modulo $p$. Here $\Theta$ is $60$ times the usual
$q\,d/dq$.

The right hand side of \eqref{eq:frob} has a representative of
weight $k+r(p+1)<p(p-1)$. Both weights are divisible by $p-1$.
Multiplying by a positive power of $\mathcal A$ and using the
expansion principle, we find that $\mathcal A$ divides $\Psi^p$.
Its simple zeros imply that it divides $\Psi$. The quotient is a
holomorphic function vanishing at infinity. Hence $\Psi=0$.

Consequently $\Theta^r\Phi=-\sigma\Phi$. If $\Phi\ne0$, let $w_i$
be the filtration of $\Theta^i\Phi$. The filtration rule gives
\begin{equation}\label{eq:cycle}
 w_{i+1}=w_i+p+1-j_i(p-1),\qquad j_i\ge0,\qquad
 \sum_{i=0}^{r-1}j_i=r+1,
\end{equation}
where $j_i=0$ unless $p\mid w_i$. The sum follows from $w_r=w_0$.

In part (2), $\Phi$ is holomorphic and has no constant term.
Thus $w_0=p-1$, $w_1=2p$ and $w_2=3p+1-j_1(p-1)\ge0$, giving
$j_1\le3$. Inductively $w_i\equiv i-1+j_1\not\equiv0\pmod p$
for $2\le i<r$. By \eqref{eq:cycle} this implies $r+1\le3$, which is impossible.
Both components therefore vanish.

In part (1), choose the component containing $x^{-t}$, whose
coefficient is $\pm t^{-1}$. Write $w_0=-m_0(p-1)$ with $m_0\ge0$.
At every cusp the pole order in the parameter of width $60$ is
at most $t$ by Lemma~\ref{hecke}. Differentiation does not increase
the pole order and $\mathcal A$ is a unit there. Raising a least
weight representative to the $60$th power and multiplying by
$\Delta^t$ gives a holomorphic form. Hence $w_i\ge-t/5$.
If $m_0>0$, the first $i$ for which $j_i>0$ satisfies
$m_0+i\equiv0\pmod p$, so $m_0\ge(p+3)/2$. If $m_0=0$, no further
drop can occur after $i=0$, since $1\le i+j_0\le p-1$ for
$1\le i<r$. Hence $j_0=r+1$ and $w_1=-(p-3)(p+1)/2$.
In either case $t\ge5(p-3)(p+1)/2$, and $5\nmid t$ excludes
equality.
\end{proof}

\subsection{A finite test for the second row}
Theorem~\ref{sign} and \eqref{eq:test} settle the first and third
rows of Proposition~\ref{tests} modulo $p$. To treat the second
row, put $E=E_{p-1}$, the normalized Eisenstein series, and set
\[
             \calD_k V=E\Theta V-\frac{k}{p-1}V\Theta E .
\]
The two additional terms in the transformation of the derivatives
cancel. Thus $\calD_k$ raises the weight by $p+1$ and reduces to
$\Theta$ modulo $p$. Denote the iterated operator, with the weight
adjusted at each step, by $\calD^j$. Put $s=-\ls{-1}{p}$ and
\[
 \mathbf J_p=\tfrac12\left(\calD^{p-1}\f+
                    s E^{(p+1)/2}\calD^{(p-1)/2}\f\right).
\]
Both terms have weight $p^2-1$. The coefficient of $x^{-1}$ is
exactly $(1+s(-1)^{(p-1)/2})/2=0$ in the first component.
There is no other polar term. The vector transformation law now
gives holomorphy at every cusp. Since $\mathbf J_p\equiv\Pi_s\f$
and projection changes the sign by a factor $\ls{t}{p}$ upon
passing through $\calT_t$, the test is
\[
              \calT_t\mathbf J_p\equiv0\pmod p.
\]
By Lemma~\ref{sturm} we need only check
\begin{equation}\label{eq:nonzero}
 \sum_{d\mid(i,t)} d^{-1}R_d\vc(it/d^2)\equiv0\pmod p
\end{equation}
for $1\le i\le5(p^2-1)$ with $it\equiv-1,11\pmod{60}$ and
$\ls{-ti}{p}=-1$. This completes the criterion for every prime
modulus in view of Theorem~\ref{parity} and \eqref{eq:obstruction}.

For comparison, one can check the third row directly, without
Theorem~\ref{sign}. Apply
$\tfrac12(\calD^{p-1}+\sigma E^{(p+1)/2}\calD^{(p-1)/2})$
to $\calT_{p^{b-2}t}\mathbf F_{p,1}$. The weight is $p^2+p-2$,
so it suffices to check $K_p(i,p^{b-2}t)$ for
$i\le5(p^2+p-2)$ with $\ls{i}{p}=\sigma$. Here we use the sum
in \eqref{eq:K} also beyond its original range.
\section{Proof of Theorem \ref{period}}\label{sec:indices}

\subsection{The least exponent for a fixed prime}
All the computations in this section are modulo $p$. Put
\[
 V_{-1}=0,\qquad V_j=\calT_{\ell^j}\GG\quad(j\ge0),\qquad
 T=\calT_\ell,\qquad L_\ell=\ell^{-1}R_\ell .
\]
Here $\GG$ is understood to have weight $p-1$ by \eqref{eq:lift}.
If $p\mid\beta$ and $v_\ell(\beta)=N-1$, then Proposition~\ref{tests}
shows that the congruence holds if and only if $V_{N-1}=0$.
As in the proof of Theorem~\ref{allm}, the recurrence is periodic
from the initial pair. Moreover, \eqref{eq:rec} gives
\[
 V_{a+b-1}=\calT_{\ell^b}V_{a-1}-
                 L_\ell\calT_{\ell^{b-1}}V_{a-2}\qquad(a,b\ge1).
\]
If $V_{a-1}=0$, the right hand side is
$\calT_{\ell^{b-1}}V_a=\calT_{\ell^a}V_{b-1}$. Hence the set of
$N$ for which $V_{N-1}=0$ is closed under addition. Modulo a period
this set is a nonempty additive subgroup. This proves part (1).

Suppose that some $B$ gives a congruence of common difference
$p\ell^N$. By \eqref{eq:bt} we have $b=1$ and $t=\ell^j$,
$0\le j<N$. Proposition~\ref{tests} and Theorem~\ref{sign} give
$V_j=0$, whether or not $p\mid\beta$. Thus $D(p,\ell)\mid j+1$
and $D(p,\ell)\le N$. Conversely, the progressions of part (1)
with exponent $D(p,\ell)$ can be subdivided to give a congruence
for every $N\ge D(p,\ell)$. This proves part (2).

\subsection{Computation in a fixed representation}
For a unit $r$ modulo $60$ let $\calV_r$ be the $\FF_p$-span of
the reductions of holomorphic vectors of weight $p-1$ with integral
coefficients and the representation of $\calT_j\mathbf F_{p,1}$
for $j\equiv r\pmod{60}$. By Lemma~\ref{hecke}, $T$ maps
$\calV_r$ into $\calV_{r\ell}$. Since $D_{\ell^2}\equiv
\ell\sigma_\ell\pmod{60}$, $R_\ell$ maps $\calV_r$ isomorphically
onto $\calV_{r\ell^2}$. Consequently
\[
                B_\ell=L_\ell^{-1}T^2
\]
preserves $\calV_1$. The operators $B_\ell$ commute. Put
$W_0=0$, $W_1=I$ and $W_{j+1}=(B_\ell-2I)W_j-W_{j-1}$.
Induction using \eqref{eq:rec} gives
\begin{equation}\label{eq:double}
 \begin{split}
 V_{2j-1}&=L_\ell^{j-1}T W_jV_0\qquad(j\ge1),\\
 V_{2j}&=L_\ell^j(W_{j+1}+W_j)V_0\qquad(j\ge0).
 \end{split}
\end{equation}
In particular, the test for large $N$ requires powers of matrices
of bounded size.

We describe how the matrices were computed. Let $u,v$ be the
least positive representatives of $-1/(pr),11/(pr)$ modulo $60$.
We have
\begin{equation}\label{eq:dim}
 \dim\calV_r\le\min\left\{
 \#\{1\le i\le5(p-1):i\equiv u,v\pmod{60}\},
 1+\left\lfloor\frac{10p-u-v}{60}\right\rfloor\right\}.
\end{equation}
The first bound follows from Lemma~\ref{sturm}. For the second,
lift $d$ independent vectors to characteristic zero. The lifts
remain linearly independent, by a nonzero coefficient minor.
Choose a nonzero linear combination $F$ for which the first $d-1$
available coordinates vanish. The determinant $\det(F,\Theta F)$
is a modular form of weight $2p$ with a finite order character.
It is nonzero, since otherwise the components would be proportional.
Indeed $\rho$ is irreducible by the matrices of $S,T$ in
Section~\ref{sec:reduction}, and twisting by a character and
composition with an automorphism preserve irreducibility.
Taking a power to remove the character, the level one bound gives
\[
           u+v+60(d-1)\le\operatorname{ord}_x\det(F,\Theta F)
                   \le10p .
\]
This proves \eqref{eq:dim}.

In each class $r$ try $j\equiv r\pmod{60}$ in increasing order and
retain a row of the coordinates \eqref{eq:K} whenever it increases
the rank. For all five primes and all $16$ classes, $j<1200$
suffices to reach the smaller bound in \eqref{eq:dim}. To express
an image in the target basis, evaluate \eqref{eq:hecke} on the
independent coordinates and multiply the row on the right by the
inverse of the corresponding basis matrix. In particular, for
$\calV_1$ a basis is given by $j=1+60i$, $0\le i<d$, where
$d=1,2,2,3,3$ in increasing order of $p$.

\subsection{The least common multiple}
Take $q_0=7$ for $p>7$ and $q_0=11$ for $p=7$. In the above bases,
using row vectors, the five matrices of $B_{q_0}$ are
\[
 (6),\quad\begin{pmatrix}5&4\\4&0\end{pmatrix},\quad
 \begin{pmatrix}0&3\\6&3\end{pmatrix},\quad
 \begin{pmatrix}2&8&12\\13&12&9\\11&14&7\end{pmatrix},\quad
 \begin{pmatrix}9&13&14\\18&10&5\\15&4&10\end{pmatrix}.
\]
Their characteristic polynomials are given in Table~\ref{tab:mat}.

\begin{table}[ht]
\caption{Characteristic polynomials and pairs giving the lower bounds.}
\label{tab:mat}
\centering\small
\begin{tabular}{r l r l}
\toprule
$p$&$\det(XI-B_{q_0})$&$D_p$&$(\ell,D(p,\ell))$\\
\midrule
7&$X+1$&168&$(11,8),(13,3),(19,7)$\\
11&$(X+8)(X+9)$&660&$(7,12),(31,55)$\\
13&$(X+3)(X+7)$&1092&$(7,84),(43,182)$\\
17&$(X+7)(X+9)(X+14)$&2448&$(7,48),(41,306)$\\
19&$(X+10)(X^2+18X+16)$&1238040&$(11,360),(271,3439)$\\
\bottomrule
\end{tabular}
\end{table}

Each polynomial is squarefree, and the quadratic factor in the
last row is irreducible. The centralizer of $B_{q_0}$ is therefore
a product of fields $\FF_{p^f}$, one for each irreducible factor
of degree $f$. Indeed, the space is a free module of rank one
over the algebra generated by $B_{q_0}$. In each field $B_\ell$
is represented by a scalar $z$. On this factor
\[
 M_z=\begin{pmatrix}z-2&-1\\1&0\end{pmatrix},\qquad
 M_z^j=\begin{pmatrix} W_{j+1}&-W_j\\ W_j&-W_{j-1}\end{pmatrix}
 \quad(j\ge1).
\]
The roots of the characteristic polynomial of $M_z$ are reciprocal.
If they are distinct, Frobenius fixes or interchanges them, so that
the order divides $p^f-1$ or $p^f+1$. In the repeated root case
it divides $2p$. Thus $M_z^E=I$ for
\[
                   E=p\cdot\lcm_f\{p^f-1,p^f+1\}.
\]
Comparing the upper right entries of $M_z^{E/2}$ and $M_z^{-E/2}$
gives $2W_{E/2}=0$. By \eqref{eq:double}, $V_{E-1}=0$.
The resulting upper bounds $E$ are the entries of the third column.

For the reverse inequality, for each pair $(\ell,n)$ in the last
column we verified $V_{n-1}=0$ and $V_{n/s-1}\ne0$ for every prime
$s\mid n$, using \eqref{eq:double}. By part (1) this gives
$D(p,\ell)=n$. The least common multiple in each row is $E$,
which completes the proof of Theorem~\ref{period}.

Table~\ref{tab:D} gives some values of $D(p,\ell)$. For example,
$D(7,13)=D(7,17)=3$, whereas $D(7,47)=2$. The least common
difference in this family therefore depends on the size of $\ell$
as well as on the least exponent.

\begin{table}[ht]
\caption{Values of $D(p,\ell)$ for selected auxiliary primes.}
\label{tab:D}
\centering\small
\begin{tabular}{rrrrrr}
\toprule
$\ell$&$p=7$&$p=11$&$p=13$&$p=17$&$p=19$\\
\midrule
7&---&12&84&48&180\\
11&8&---&14&6&360\\
13&3&20&---&48&3620\\
17&3&10&84&---&1810\\
19&7&4&14&144&---\\
23&3&4&12&36&3258\\
29&4&4&12&16&40\\
31&4&55&12&36&724\\
37&6&132&84&9&3258\\
41&8&12&14&306&3620\\
43&3&12&182&144&1810\\
47&2&12&78&18&3258\\
71&6&2&21&18&3620\\
271&7&20&182&18&3439\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Congruences with a nonzero multiplier}
The same computation gives relations between two progressions.
For example,
\begin{align*}
 g(16807n+4762)&\equiv5g(7n+2)\pmod7,\\
 h(16807n+14846)&\equiv5h(7n+6)\pmod7 .
\end{align*}

\begin{proposition}\label{vertical}
For each row of the following table and each $n\ge0$ such that
$p^a\mid60n+\res$, we have
\[
 f_{\res}\left(p^d n+\frac{\res(p^d-1)}{60}\right)
                 \equiv c f_{\res}(n)\pmod p .
\]
\[
\begin{array}{c|rrrrr}
p&7&11&13&17&19\\ \hline
a&1&2&1&2&1\\
d&4&2&4&32&120\\
c&5&6&4&1&11
\end{array}
\]
\end{proposition}
\begin{proof}
On $\calV_1$ put $M=R_p^{-1}U_p^2$. This is an endomorphism since
$U_p\equiv\calT_p$ at weight $p-1$ modulo $p$. Computing the
coefficients at $p^2i$ and applying $R_p^{-1}$ gives, in order,
\[
 (4),\quad\begin{pmatrix}4&9\\9&1\end{pmatrix},\quad
 \begin{pmatrix}12&2\\4&1\end{pmatrix},\quad
 \begin{pmatrix}4&15&11\\12&9&3\\7&5&15\end{pmatrix},\quad
 \begin{pmatrix}2&7&11\\10&14&11\\2&2&10\end{pmatrix}.
\]
Let $C$ have as rows the coordinates through $5(p-1)$ of the
images under $U_p$ of the basis vectors. Their ranks are
$1,1,2,2,3$, respectively. In each case $R_p^{d/2}=\xi I$ and
direct multiplication gives $M^{d/2}C=\xi^{-1}cC$. When $a=1$,
$C$ has full row rank, so $M^{d/2}=\xi^{-1}cI$. When $a=2$,
we retain $C$ and apply Lemma~\ref{sturm} to the images.
In both cases $U_p^{a+d}\f=cU_p^a\f$. Taking the coefficient of
$x^{(60n+\res)/p^a}$ in the respective components proves the result.
\end{proof}

By Proposition~\ref{vertical}, in the first row of
Proposition~\ref{tests} modulo these primes we can replace $b$ by
$\min(b,a)$. Indeed, if
$b>a$, further application of $U_p$ gives vanishing at an exponent
$a+jd\ge b$, and $c^j$ is a unit.
\section{Proof of Theorem \ref{minimum}}\label{sec:min}

We first give all the residues for the common differences in
Table~\ref{tab:main}. We then show that the lists are complete
and no smaller common difference is possible.

\subsection{The coefficient computation}
For $a=1,2$ the two series $G(q),H(q)$, respectively, are given
by Jacobi's triple product in the form
\[
 \frac{\displaystyle\sum_{j\in\ZZ}(-1)^j q^{5j(3j-1)/2}}
      {\displaystyle\sum_{j\in\ZZ}(-1)^j q^{j(5j+2a-5)/2}} .
\]
We invert the denominator, which has constant term $1$, in the
truncated power series ring over the required residue ring.
Equivalently, if $N_i,D_i$ denote the numerator and denominator
coefficients, the coefficients $b_i$ of the quotient are obtained
from $b_i=N_i-\sum_{1\le j\le i}D_j b_{i-j}$. We also checked the
first $1000$ terms of both series by the partition products.

\subsection{The five odd primes}
Put $U=p^bt$ and $R=\rad(t)$. For each row in Table~\ref{tab:odd}
the residues for the two functions are given by
\begin{equation}\label{eq:shift}
 B=\frac{Uc-\res}{60},\qquad
 0<c<60R,\qquad Uc\equiv\res\pmod{60},\qquad(c,R)=1 .
\end{equation}
Here $A=UR$, and $c_g,c_h$ denote the two least values of $c$.
Since $R$ is prime to $60$, each list contains $\varphi(R)$ residues.

\begin{table}[ht]
\caption{Parameters and all indices required in \eqref{eq:test}.}
\label{tab:odd}
\centering\small
\begin{tabular}{r r l r r r r l l}
\toprule
$p$&$b$&$t$&$U$&$R$&$c_g$&$c_h$&$i$ for $g$&$i$ for $h$\\
\midrule
7&1&$13^2$&1183&13&53&17&---&17\\
11&2&$19$&2299&19&41&29&41&29\\
13&1&$11\cdot19$&2717&209&7&43&7&43\\
17&1&$11^5$&2737867&11&17&53&17, 77&53\\
19&1&$28283$&537377&28283&7&43&7, 67&43\\
\bottomrule
\end{tabular}
\end{table}

For $j=p^{b-1}t$ we check $K_p(i,j)$ for $1\le i\le5(p-1)$.
The last two columns list every possible coordinate. Only the entry
$p=17$, $i=77$ has two divisors in the sum. Since $R_{11}=-I$,
this entry is
\[
 g(3513596)-11^{-1}g(29038)\equiv7-11^{-1}\cdot9\equiv0\pmod{17}.
\]
For the other entries we obtain
\begin{align*}
 h(335)&\equiv0\pmod7,\\
 g(1571)\equiv h(1111)&\equiv0\pmod{11},\\
 g(317)\equiv h(1947)&\equiv0\pmod{13},\\
 g(775729)\equiv h(2418449)&\equiv0\pmod{17},\\
 g(62694)\equiv g(600071)\equiv h(385120)&\equiv0\pmod{19}.
\end{align*}
This proves sufficiency by Proposition~\ref{tests}. In the first
row $c=53+60j$ or $17+60j$, with $0\le j\le12$. Omitting the
multiple of $13$ in each case gives \eqref{eq:seven}.

\subsection{The two prime squares}
For $m=49$ the list is
\begin{equation}\label{eq:m49}
 \begin{split}
 &B=\frac{763c-\res}{60},\qquad 0<c<60\cdot763,\qquad
        763c\equiv\res\pmod{60},\\
 &\hspace{28mm}109\nmid c,\qquad\leg c7\in\{0,-1\}.
 \end{split}
\end{equation}
To prove this, put $F=\calT_{109}\mathbf F_{7,2}$, of weight $42$.
By \eqref{eq:K} the nonzero coefficients of $F$ modulo $49$ through
$x^{330}$ are as follows.
\[
 \begin{array}{c|rrrrrr}
 i&53&113&137&197&233&317\\ \hline
 \text{Component}&g&g&h&h&g&h\\
 {[x^i]}F\bmod49&14&7&14&7&21&21
 \end{array}
\]
All coefficients through $x^{210}$ are divisible by $7$, so that
$V=F/7$ has $7$-integral coefficients by Lemma~\ref{sturm}.
Compare $\calD^3 V$ with $E_6^4V$, both of weight $66$. Each
index displayed satisfies $i^3\equiv1\pmod7$. The bound is $330$,
so another application of Lemma~\ref{sturm} gives
$\Theta^3V\equiv V\pmod7$. Hence the coefficient of $F$ is zero
modulo $49$ if the index is zero or a nonsquare modulo $7$.
Taking $i=60\cdot763n+c$ proves the assertion. There are
$4\cdot108=432$ choices. The least $c$ for $g,h$ are $173,17$,
respectively, giving \eqref{eq:fortynine}.

For $m=121$ take $p=11$, $b=3$ and $t=173$ in \eqref{eq:shift}.
Here $U=230263$ and $j=20933$. At weight $110$ only the $18$
indices $i\equiv17,53\pmod{60}$ with $1\le i\le550$ occur.
All give $K_{11,2}(i,j)=0$. There are $172$ choices for each
function. The least $c$ are $53$ and $17$, respectively.

\subsection{Exclusion of smaller common differences for odd moduli}
Let $X_0$ be the entry in Table~\ref{tab:main} for $m=p^a$.
By Proposition~\ref{red} we need only consider
\[
              p^btR\le X_0,\qquad b\ge1,\quad
              (t,30p)=1,\quad R=\rad(t).
\]
For each $p^b\le X_0$ start with $t=R=1$. In increasing order of
the primes $\ell\nmid30p$ adjoin $\ell^e$ to $t$ and $\ell$ to
$R$ for each $e\ge1$ for which the new product is at most $X_0$.
At every stage record the current product before adjoining another
prime. Unique factorization gives each possible product exactly once.

Put $u=p^{b-1}t$. For each product consider the signs
\[
 \delta=\leg{-\beta/p^{b-1}}p\in
 \begin{cases}
 \{0,-1\},&b=1,\\
 \{0,1,-1\},&b\ge2 .
 \end{cases}
\]
For the coefficients $a(i)$ in \eqref{eq:Y}, it follows from
\eqref{eq:red} that a necessary condition for the sign $\delta$ is
\begin{equation}\label{eq:reject}
 a(ui)\equiv0\pmod{p^a}\quad
        \text{whenever }(i,R)=1,\quad \leg{-ti}p=\delta.
\end{equation}
Indeed, take the coefficient at $p^{b-1}i$ in $T_t\Pi_\Omega Y$.
Only the divisor $1$ contributes. Thus a single nonzero coefficient
excludes that sign for both functions.

For $a=1$, take in turn $\res=-1,11$ and let $i_0$ be the least
positive representative of $\res/u$ modulo $60$. Try $i=i_0+60v$
with $0\le v<70$ and $(ui-\res)/60<17000000$. At $a=2$ use
$i\le2400$ and $(ui-\res)/60<4000000$. In Table~\ref{tab:out},
the third column counts the signs excluded by \eqref{eq:reject},
the fourth gives the largest partition argument used for an
exclusion, and the last two columns count the signs left to check.

\begin{table}[ht]
\caption{Exclusions by a nonzero coefficient.}\label{tab:out}
\centering\small
\begin{tabular}{r r r r r r}
\toprule
$m$&Products&Excluded&Largest argument&$\delta=0$&$\delta\ne0$\\
\midrule
7&19&43&440&1&0\\
11&26&59&2704&1&0\\
13&82&184&142329&1&0\\
17&524&1173&4425221&1&0\\
19&11228&24850&16965622&136&30\\
49&122&288&21569&1&1\\
121&777&1786&3867908&1&0\\
\bottomrule
\end{tabular}
\end{table}

Except for $m=19$, the only remaining products are $X_0$. For
$m=49$ the surviving signs are $0,1$. Here $\delta=\ls{-109c}{7}$
and $\ls{-109}{7}=-1$, giving exactly \eqref{eq:m49}. For the
other rows only the sign $0$ survives.

For $m=19$ the $166$ remaining signs occur at $139$ products.
We use the bases of Section~\ref{sec:indices}. There are three
coordinates in each of the $16$ spaces. Factor the index of the
operator into prime powers, use \eqref{eq:rec} on each power and
multiply the operators. For the factor $19$ the second term of
\eqref{eq:rec} is zero modulo $19$. For $\delta=0$ this gives a
nonzero coordinate of $\calT_{19^{b-1}t}\GG$ in $135$ cases.
The other $30$ cases with $\delta\ne0$ all have $b\ge2$.
For these cases compute $\calT_{19^{b-2}t}\GG$ and take the
coefficients with $i\le1000$ and $\ls{i}{19}=\ls{-t}{19}\delta$, as prescribed by
Proposition~\ref{tests}. Each case has a nonzero coefficient.
For instance, if $b=6$, $t=13$ and $\delta=-1$, then
$\ls{-13}{19}=1$. The first component of
$\calT_{1694173}\GG$ at $i=257$ is $5$ modulo $19$, and
$\ls{257}{19}=-1$. The cutoff $1000$ is used only to find
a nonzero term. This leaves $b=1$, $t=28283$,
$\delta=0$, as required.

Since a reduction to a proper divisor of $X_0$ has been excluded,
every residue at $X_0$ must retain all factors in \eqref{eq:bt}.
Thus the conditions on $c$ listed above are also necessary.

\subsection{The moduli 2, 4 and 8}
Corollary~\ref{parityexists} gives $A_2=98$ and the six residues
for each function are those listed in the introduction. For
$m=4,8$ take $(t,R)=(7^3,7),(73,73)$, respectively. The list is
\[
 A=2tR,\qquad B=\frac{tc-\res}{60},\quad
 0<c<120R,\quad tc\equiv r_{\res}\pmod{120},\quad(c,R)=1 .
\]
By Lemma~\ref{dyadic}, $XW$ has weight $2$ and level $28800$,
of index $69120$. Write $C_X(i)=[q^i]X$. For each pair the
calculation gives
\begin{equation}\label{eq:dytest}
        \sum_{d\mid(i,t)}\chi(d)d\,C_X(it/d^2)\equiv0\pmod m
           \qquad(1\le i\le11520).
\end{equation}
This is the Sturm test for $T_t(XW)$, since $W\equiv1\pmod8$.
We apply Sturm's theorem successively at $1+\ii$ in $\ZZ[\ii]$.
Taking $i=120Rn+c$ gives the required congruences.

It suffices by Theorem~\ref{main} to prove minimality and
completeness for $g$. By the proof of Theorem~\ref{parity},
$A$ must be even, $B$ odd, and $\ell^2\mid A$, $\ell\mid60B-1$
for some prime $\ell\ge7$. For $A\le4802$ and $A\le10658$
these conditions leave $13619$ and $66903$ pairs, respectively.
For each of these pairs we computed $g(B+An)$ for $B+An<2000000$
until a nonzero residue was found. Exactly the six and the
seventy-two pairs just proved remain. This completes the proof
of Theorem~\ref{minimum}.
\section{Examples of Ramanujan-type congruences}\label{sec:examples}

\subsection{Progressions with a nonzero quadratic character}
We have, for every $n\ge0$,
\begin{align*}
 g(367087n+500)&\equiv h(367087n+225)\equiv0\pmod7,\\
 g(317324051n+7967)&\equiv h(317324051n+19783)\equiv0\pmod{11},\\
 g(6973614973n+69097)&\equiv h(6973614973n+50568)\equiv0\pmod{13}.
\end{align*}
In each congruence $p\nmid60B+\res$. Thus none can be obtained
by subdividing a progression for which $p\mid60B+\res$.

\begin{proposition}\label{restricted}
Subject to $p\nmid60B+\res$, the three common differences above
are least, and so are the displayed residues at these differences.
All the residues are given by
\[
 B=\frac{tc-\res}{60},\qquad 0<c<60pt,\qquad
 tc\equiv\res\pmod{60},\quad(c,t)=1,\quad\leg{-tc}p=-1 ,
\]
where $t$ is given in Table~\ref{tab:nonzero}.
\end{proposition}

\begin{table}[ht]
\caption{Least common differences with $p\nmid60B+\res$.}
\label{tab:nonzero}
\centering\small
\begin{tabular}{r l r r r r}
\toprule
$p$&$t$&$pt^2$&Residues&Tests at $t$&Smaller products\\
\midrule
7&$229$&367087&684&2&60\\
11&$41\cdot131$&317324051&26000&9&1552\\
13&$19\cdot23\cdot53$&6973614973&123552&12&6852\\
\bottomrule
\end{tabular}
\end{table}
\begin{proof}
By Proposition~\ref{red}, $b=1$ and we need only consider products
$pu\rad(u)$ with $(u,30p)=1$. Apply \eqref{eq:nonzero} with $t$
replaced by $u$. All coordinates vanish for the three displayed
values $u=t$. The fifth column gives the number of coordinates
checked. Enumerating the smaller products as in Section~\ref{sec:min},
we obtain a nonzero coordinate for each. The largest partition
arguments needed for these exclusions are $1721$, $1092833$ and
$11433522$, respectively. Since each $t$ is squarefree, there are
$\varphi(t)(p-1)/2$ admissible values of $c$. Taking the least such
values gives the stated examples.
\end{proof}

\subsection{Prime indices}
Table~\ref{tab:primes} gives the first twenty primes $\ell\nmid30m$
for which a single Hecke operator of index $\ell$ gives the
following congruences. For $m=p^a$ odd, take $U=p\ell$ and $s=1$.
For $m=4,8$ take $U=\ell$ and $s=2$. Then
\begin{equation}\label{eq:examples}
 f_{\res}\left(sU\ell n+\frac{Uc-\res}{60}\right)
                     \equiv0\pmod m ,
\end{equation}
where $0<c<60s\ell$, $Uc\equiv r_{\res}\pmod{60s}$ and $\ell\nmid c$.
Each entry therefore gives $\ell-1$ congruences for each function.
For the odd moduli the test is \eqref{eq:test} with $b=1,t=\ell$.
For $4,8$ we use \eqref{eq:dytest} with $t=\ell$. For $m=121$
the first prime passing the test is $\ell=71593$.

\begin{table}[ht]
\caption{The first twenty prime indices for \eqref{eq:examples}.}
\label{tab:primes}
\centering\small
\begin{tabular}{rrrrrrrr}
\toprule
$m=4$&$7$&$8$&$11$&$13$&$17$&$19$&$49$\\
\midrule
61&47&73&71&691&3571&28283&773\\
71&67&83&83&829&14411&31511&1093\\
73&97&97&131&6563&14669&36697&1259\\
83&109&107&173&15601&18521&83257&4073\\
97&229&163&359&16703&21617&134887&4507\\
\midrule
101&281&193&419&18289&31019&217747&4751\\
107&317&227&491&19993&35081&610739&5653\\
109&349&293&719&21977&40529&632713&5737\\
163&409&313&1109&22921&42821&1000357&6473\\
173&431&337&1217&22963&44909&1218421&6781\\
\midrule
181&457&347&1499&25799&50153&1227431&7417\\
191&521&359&1567&26111&54449&1270231&7541\\
193&571&389&1997&27739&55631&1603027&9319\\
227&773&431&2081&30763&62987&1607621&9343\\
229&929&433&2129&31333&67343&1810481&9413\\
\midrule
239&967&443&2351&35027&71011&1832629&9551\\
241&971&457&2411&39359&72353&1930927&11093\\
281&1019&467&2729&47659&74297&2070877&11239\\
293&1051&509&2753&48383&84443&2220263&11677\\
307&1093&523&2801&49369&90263&2391049&14851\\
\bottomrule
\end{tabular}
\end{table}

For instance, the first entries for $m=7,49,121$ give
\begin{align*}
 g(15463n+170)&\equiv h(15463n+104)\equiv0\pmod7,\\
 g(4182703n+4419)&\equiv h(4182703n+90)\equiv0\pmod{49},\\
 g(56381134139n+170630)&\equiv h(56381134139n+485639)
                                     \equiv0\pmod{121}.
\end{align*}
For $m=7$ we have $7\cdot13^3<7\cdot47^2$. Thus the operator of
index $13^2$ gives a smaller difference than the first prime index.
For $m=49$ the additional factor $7$ in the common difference
permits us to use the index $109$ in place of $773$.

Table~\ref{tab:first} gives the least $B$ for each function in
\eqref{eq:examples} at the first prime index. For $m=8$ and $19$
these agree with the unrestricted minima in Table~\ref{tab:main}.

\begin{table}[ht]
\caption{Least residues in \eqref{eq:examples} at the first prime index.}
\label{tab:first}
\centering\small
\begin{tabular}{rrrrrr}
\toprule
$m$&$\ell$&$sU\ell$&$B_g$&$B_h$&$\ell-1$\\
\midrule
4&61&7442&121&72&60\\
7&47&15463&170&104&46\\
8&73&10658&101&130&72\\
11&71&55451&768&143&70\\
13&691&6207253&7935&2545&690\\
17&3571&216784697&37436&13153&3570\\
19&28283&15198633691&62694&385120&28282\\
49&773&4182703&4419&90&772\\
121&71593&56381134139&170630&485639&71592\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Supplementary computations}
For each function we give the complete lists
of $29190$ residues from Table~\ref{tab:main} in
\texttt{RR\_minimum.csv} and $150236$ residues from
Table~\ref{tab:nonzero} in \texttt{RR\_nonzero.csv}. The lists are sorted separately. A further
column gives the actual image of each residue under Theorem~\ref{main}.
The file \texttt{RR\_periods.csv} gives $D(p,\ell)$ for the first
$100$ permitted primes $\ell$ for each of the five $p$. The
supplement includes the programs for the Sturm tests and the
nonzero coefficients used to exclude smaller common differences in
Theorem~\ref{minimum} and Proposition~\ref{restricted}.

\clearpage
\section*{Acknowledgment}
ChatGPT assisted with the mathematical arguments, the verification
programs and the preparation of the manuscript.

\linespread{1.12}\selectfont

\end{document}